\documentclass[11pt]{article}
\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,geometry,xcolor,enumitem}
\usepackage[colorlinks=true,linkcolor=.,citecolor=.,urlcolor=.]{hyperref}
\newcommand{\strat}[1]{\emph{Strategy.} #1\par\smallskip}
\newcommand{\Tf}{\mathfrak T}
\newcommand{\tr}{\operatorname{tr}}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\spt}{\operatorname{spt}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Leb}{\mathcal L}
\newcommand{\Haus}{\mathcal H}
\newcommand{\Tan}{\operatorname{Tan}}
\newcommand{\Kc}{\mathsf K}
\title{Marstrand's density theorem for norms and for convex bodies with analytic boundary}
\author{Andrew Lorent\\[2pt]
\small Department of Mathematical Sciences, University of Cincinnati,\\ \small Cincinnati, OH 45221, USA\\ \small \texttt{lorentaw@uc.edu}}
\date{1 January 2027}
\usepackage{cancel}
\begin{document}
\sloppy
\maketitle
\begin{abstract}
Marstrand's theorem says that a non-zero Radon measure on $\R^n$ can have positive and finite $\alpha$-dimensional density at almost every point only if $\alpha$ is an integer. We prove this for the balls of an arbitrary norm on $\R^n$, without any assumption on smoothness or strict convexity. We also prove it when the balls are the translates and dilates of a convex body that is not symmetric, if the origin is in the interior of the body and its boundary is real-analytic. In both cases, if $\alpha\ge1$, then at almost every point some tangent measure is a multiple of $\alpha$-dimensional area on a plane. For norms we show that a certain matrix-valued measure is divergence-free, and that therefore blow-ups of uniform measures are invariant under translations. This argument needs the symmetry of the ball. For analytic bodies we average uniform measures over points and scales, and use that the average is homogeneous and symmetric. Then we compare the measure of a thin layer at the boundary of the body with the measure of the boundary. As a consequence, $\alpha$ is an integer for all convex bodies in a dense $G_\delta$ set.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Results}
A \emph{convex body} is a compact convex subset of $\R^n$, $n\ge1$, with non-empty interior. Let $\Kc\subset\R^n$ be a convex body with $0$ in its interior. For $z\in\R^n$ and $r>0$ let
\begin{equation}\label{eq:ball}
B(z,r)=z+r\operatorname{int}\Kc .
\end{equation}
Let $\alpha\in\R$. A Radon measure $\mu$ on $\R^n$ has \emph{positive finite $\alpha$-density for $\Kc$} if for $\mu$-almost every $z$ the limit
\begin{equation}\label{eq:density}
\Theta^\alpha(\mu,z)=\lim_{r\to0}\frac{\mu(B(z,r))}{r^\alpha}
\end{equation}
exists and lies in $(0,\infty)$. If $-\Kc=\Kc$, then $\Kc$ is the closed unit ball of a norm on $\R^n$, and $B(z,r)$ is the open ball of this norm with centre $z$ and radius $r$. Every norm on $\R^n$ arises in this way. A measure is \emph{flat} if it is a positive multiple of $m$-dimensional area on an $m$-dimensional linear subspace of $\R^n$, $1\le m\le n$. Tangent measures are defined in Definition~\ref{def:uniform}.

\begin{maintheorem}\label{thm:A}
Let $\Kc$ be the closed unit ball of any norm on $\R^n$, and let $\mu\ne0$ be a Radon measure on $\R^n$ with positive finite $\alpha$-density for $\Kc$. Then $\alpha\in\{0,1,\dots,n\}$. If $\alpha\ge1$, then at $\mu$-almost every $z$ some tangent measure of $\mu$ is flat, of dimension $\alpha$.
\end{maintheorem}

No smoothness or strict convexity of the norm is assumed. In the second theorem the body need not be symmetric about $0$, but its boundary has to be analytic.

\begin{maintheorem}\label{thm:D}
Let $\Kc\subset\R^n$ be a convex body with $0$ in its interior whose boundary is a real-analytic hypersurface. Let $\mu\ne0$ be a Radon measure on $\R^n$ with positive finite $\alpha$-density for $\Kc$. Then $\alpha\in\{0,1,\dots,n\}$. If $\alpha\ge1$, then at $\mu$-almost every $z$ some tangent measure of $\mu$ is flat, of dimension $\alpha$.
\end{maintheorem}

For example, $\Kc$ can be any ellipsoid that contains $0$ in its interior, with its centre at another point. The curvature of the boundary may be $0$ at some points, as for the body $\{z\in\R^2:z_1^4+z_2^4\le1\}$. Let $\mathcal K$ be the set of all convex bodies in $\R^n$ with $0$ in their interior, with the Hausdorff distance. A set is a \emph{$G_\delta$ set} if it is a countable intersection of open sets.

\begin{corollary}\label{cor:generic}
There is a dense $G_\delta$ set $\mathcal G\subset\mathcal K$ with the following property. If $\Kc\in\mathcal G$ and if $\mu\ne0$ is a Radon measure on $\R^n$ with positive finite $\alpha$-density for $\Kc$, then $\alpha\in\{0,1,\dots,n\}$.
\end{corollary}

We do not know whether $\alpha$ is an integer for every convex body with $0$ in its interior.

\subsection{Earlier results}
For the Euclidean norm Theorem~\ref{thm:A} is due to Marstrand \cite{Mar}; see also \cite[Chapter~14]{Mat}. For $n=2$ and an arbitrary norm the first statement of Theorem~\ref{thm:A} is the theorem of Del Nin and Merlo \cite{DNM}. Lorent \cite{Lor,Lor2} studied measures with density for the maximum norm, and in \cite{Lor3} he proved that $\alpha$ is an integer for norms with a polytope as unit ball if $\alpha\in[0,2]$. If a power of the norm is a polynomial, it is known that $\alpha$ is an integer: Del Nin and Merlo note in \cite[Section~1]{DNM} that for homogeneous groups with a polynomial norm this follows from the method of Kirchheim and Preiss \cite{KP}; see also the theorem of Chousionis and Tyson \cite{CT} for the Heisenberg group. For general norms on $\R^n$, $n\ge3$, Del Nin and Merlo explain in \cite[Section~1.3]{DNM} that the first part of their argument works in every dimension, and that further work is needed for the second.

The theorems give one flat tangent measure at almost every point. They do not say that all tangent measures are flat, and they do not say that $\mu$ is rectifiable. For the Euclidean norm rectifiability is the theorem of Preiss \cite{Pre}. For a strictly convex norm on $\R^n$ and an integer $m$, Wilson \cite{Wil} proved that a set of finite $m$-dimensional Hausdorff measure with respect to this norm is $m$-rectifiable if and only if its $m$-dimensional density is equal to $1$ at almost every point of the set. For the maximum norm on $\R^3$ and $\alpha=2$ there are uniform measures that are not flat. If $u:\R^2\to\R$ is $1$-Lipschitz for the maximum norm, then $z'\mapsto(z',u(z'))$ is an isometry of $\R^2$ with the maximum norm onto the graph of $u$, so the image of $\Leb^2$ under this map is uniform. For balls that are not the dilates $\lambda\Kc$ of a convex body $\Kc$, even the existence of one flat tangent measure can fail: Merlo, Mourgoglou and Puliatti \cite[Theorem~1.2]{MMP} constructed a measure on $\R\times\R$ with the parabolic metric $\max\{|y-y'|,|s-s'|^{1/2}\}$, for which every ball of radius $r$ with centre in the support has measure $r^2$, but at almost every point no tangent measure is a multiple of length on the line $\{0\}\times\R$, the only homogeneous subgroup of dimension $2$ in this metric.

\subsection{Idea of the proof of Theorem~\ref{thm:A}}
Let $N$ be the norm. Tangent measures $\nu$ of $\mu$ are \emph{uniform}: there is $c>0$ with $\nu(B(z,r))=cr^\alpha$ for all $z\in\spt\nu$ and $r>0$. So for a smooth function $\varphi$ on $[0,\infty)$ with compact support that is constant near $0$ the function $z\mapsto\int\varphi(N(w-z))\,d\nu(w)$ is constant on $\spt\nu$. Suppose that no tangent measure is carried by a hyperplane. In general we first pass to a subspace of the smallest dimension that carries a tangent measure, and work in this subspace (see Lemma~\ref{lem:reduction}). Then this function is differentiable at every point $z\in\spt\nu$, although $N$ need not be differentiable everywhere: we show in Lemma~\ref{lem:sing} that $\nu$ does not charge the set of all $w$ such that $N$ is not differentiable at $w-z$, so we can differentiate under the integral. By standard arguments (see \cite[Lemma~5]{Lor} and \cite[Lemmas~3 and~5]{Lor3} for the sup norm or a polytope norm, and \cite[Proposition~3.4 and Corollary~3.5]{DNM} for arbitrary norms) it turns out that its gradient at $z$ must be zero, because otherwise every tangent measure of $\nu$ at $z$ would be carried by the hyperplane orthogonal to the gradient (see Lemma~\ref{lem:order1}). Define $g:\R^n\to\R^n$ by $g(y)=\nabla(\varphi\circ N)(y)=\varphi'(N(y))\,\nabla N(y)$ if $N$ is differentiable at $y$, and $g(y)=0$ if it is not. The value $0$ plays no role in the integrals below, because by Lemma~\ref{lem:sing}, for $z\in\spt\nu$, the points $w$ such that $N$ is not differentiable at $w-z$ form a set of $\nu$-measure zero. Since the gradient is zero on $\spt\nu$, we get
\[
\int g\Bigl(\frac{w-z}r\Bigr)\,d\nu(w)=0\qquad(z\in\spt\nu,\ r>0).
\]
We call this the \emph{identity of order one}, because it says that the first derivatives of the function $z\mapsto\int\varphi(N(w-z)/r)\,d\nu(w)$ are zero on $\spt\nu$. We test this identity with a vector field $X$, and use that $g$ is odd. The result is a weak form of a differential equation: the matrix-valued functions $\tau_r(z)=\int g(y)\otimes y\,d\nu_{z,r}(y)$, where $\nu_{z,r}$ is $\nu$ rescaled at $z$ by the factor $r$, satisfy $\operatorname{div}(\tau_r\nu)\to0$ as $r\to0$. A weak limit $\tau$, with the entries $\tau^{ij}$, satisfies
\begin{equation}\label{eq:introdiv}\tag{$*$}
\operatorname{div}(\tau\nu)=0\qquad\text{in the sense of distributions,}
\end{equation}
that is, $\int\sum_{i,j=1}^n\partial_jX_i(z)\,\tau^{ij}(z)\,d\nu(z)=0$ for every $X\in C^1_c(\R^n;\R^n)$ (see Lemma~\ref{lem:divfree}). The trace of $\tau$ is a non-zero constant, by uniformity. For $\nu$-almost every $z$ the matrix field $\tau$ is almost constant near $z$, because $\nu$-almost every $z$ is a Lebesgue point of $\tau$. By \eqref{eq:introdiv} it follows (see Lemma~\ref{lem:invariance}) that for $\nu$-almost every $z$ every tangent measure of $\nu$ at $z$ is invariant under translations in the directions of the rows of $\tau(z)$. We choose the uniform measure for which the space $W$ of these translations has the largest dimension. Then the rows of $\tau$ lie in $W$, and the trace can be computed in two ways. One gives $-\alpha M$ and the other $-\dim W\,M$, with the same number $M>0$. Hence $\alpha=\dim W$. It follows that some tangent measure of the chosen measure is carried by $W$. Since no tangent measure is carried by a hyperplane, $W=\R^n$, and the chosen measure is a multiple of Lebesgue measure.

Three ingredients of this proof are known. For norms with a polytope as unit ball they are in \cite{Lor3}: the reduction to a space of the smallest dimension \cite[Section~3.3]{Lor3}; the idea that a measure that charges the points where $N$ is not differentiable has a tangent measure carried by a hyperplane \cite[Lemma~2]{Lor3}; and the identity of order one, if the tangent measures are not carried by hyperplanes \cite[Lemmas~3 and~5]{Lor3}. Del Nin and Merlo describe all three for an arbitrary norm on $\R^n$ in the introduction of \cite{DNM}. They prove the identity of order one in every dimension \cite[Section~3]{DNM}, and they carry out the other two in the plane. We give proofs for completeness. What we add is the use of this identity for $n\ge3$: the divergence-free matrix field, the invariance of the blow-ups, and the two computations of the trace. The passage from a divergence-free matrix-valued measure to translation invariant blow-ups is well known; it is used, for instance, in the theory of measures that satisfy linear differential equations \cite{DPR,ADHR} and of varifolds with bounded anisotropic first variation \cite{DDG}.

\subsection{Idea of the proof of Theorem~\ref{thm:D}}
If $\Kc$ is not symmetric, then $g$ is not odd, and the matrix field is not available. Instead we use derivatives of all orders. As for Theorem~\ref{thm:A}, we first pass to a subspace of the smallest dimension that carries a tangent measure; sections of $\Kc$ with subspaces have again an analytic boundary. So we may suppose that no tangent measure is carried by a hyperplane. Suppose that $\alpha<n$. Let $N$ be the gauge of $\Kc$, that is, the function with $B(z,r)=\{y:N(y-z)<r\}$. As $N$ is smooth away from $0$, all derivatives of positive order of $z\mapsto\int\varphi(N(w-z))\,d\nu(w)$, with $\varphi$ as above, vanish on $\spt\nu$, for every uniform measure $\nu$ that occurs. For $r>0$ let $\Xi^{(r)}$ be the average of the rescaled measures $\nu_{x,r}$ over the points $x\in B(0,1)$ with respect to $\nu$. The measure $\Xi$ is a weak limit, as $\varepsilon\to0$ along a sequence, of the averages of the measures $\Xi^{(r)}$ over the scales $r\in(\varepsilon,1)$ with respect to $\frac{dr}r$. The average over the scales makes $\Xi$ homogeneous of degree $\alpha$. The average over the points makes it symmetric, that is, $\Xi(-A)=\Xi(A)$ for all Borel sets $A$, because $\Xi^{(r)}$ describes the distribution of the rescaled differences $\frac{z-x}r$ of points $x$, $z$ of the support. Since $\Xi$ is homogeneous, it is in polar coordinates the product of $s^{\alpha-1}ds$ and a finite measure $P$ on the unit sphere $\mathbb S^{n-1}$. So the function $V(u)=\Xi(u+\operatorname{int}\Kc)$ is equal to $\frac1\alpha\int_{\mathbb S^{n-1}}\varrho(\theta,u)^\alpha\,dP(\theta)$ if $0\in u+\operatorname{int}\Kc$, where $\varrho(\theta,u)$ is the length of the part of the ray from $0$ in the direction $\theta$ that lies in $u+\operatorname{int}\Kc$. This length is real-analytic in $(\theta,u)$, because the boundary of $\Kc$ is analytic and the ray is not tangent to the boundary of $u+\Kc$ at the point where it leaves this set. So $V$ is real-analytic for these $u$. We show that all derivatives of $V$ of positive order vanish at $u=0$; this is first proved for an average of $\Xi(u+r\operatorname{int}\Kc)$ over $r$. So $V$ is constant on $-\operatorname{int}\Kc$. Since $\Xi$ is homogeneous, this gives $\Xi(r\operatorname{int}\Kc-x)=c\,r^\alpha$ for all $r>0$ and all $x\in r\operatorname{int}\Kc$. For $0<s<1$ let $S=\operatorname{int}\Kc\setminus s\operatorname{int}\Kc$. This is a thin layer at the boundary $\partial\Kc$ if $s$ is close to $1$. With the symmetry of $\Xi$ and Fubini's theorem we find that the average of $\Xi(S-x)$ over the points $x\in S$ is equal to
\[
c\,\Bigl(1-s^n\,\frac{1-s^\alpha}{1-s^n}\Bigr),
\]
and this tends to $c\,(1-\frac\alpha n)>0$ for $s\to1$. It follows that $\Xi(\partial\Kc-x_0)>0$ for some $x_0\in\partial\Kc$. But $\partial\Kc$ contains no segments, because it is analytic. So every ray from $x_0$ meets $\partial\Kc$ in at most one other point, and since $\Xi$ is homogeneous, $\Xi(\partial\Kc-x_0)=0$, a contradiction.

The two averages are known in other contexts. The average over the points corresponds to the autocorrelation of a measure, which is used in the mathematical theory of diffraction; there the average is taken over large cubes, and the autocorrelation is even positive definite \cite[Sections~2 and~3]{Hof}. We need only the symmetry. Averages over scales with respect to $\frac{ds}s$ are used in the definition of tangent measure distributions and of average tangent measures; the latter were introduced by Graf \cite{Gra}, see \cite[Section~2]{MP}.

\subsection{Methodology and use of AI}\label{sec:ai}
The proofs of Theorems~\ref{thm:A} and~\ref{thm:D} and of Corollary~\ref{cor:generic} were found by Claude Code (Anthropic) with the model Claude Opus 5.6. They are a side result of the author's ongoing work on generalizing Preiss's theorem \cite{Pre} to wider classes of norms. The author claims no credit for these proofs.

Claude Code also wrote the first draft of the paper, searched the literature, and was used to look for errors in the proofs. The author went through the paper line by line with Claude Code, asking for explanations, simpler arguments and clearer wording. The new wording was drafted by Claude Code and chosen or corrected by the author.

Theorems~\ref{thm:A} and~\ref{thm:D} and Corollary~\ref{cor:generic} have also been formally verified in the proof assistant Lean~4 with its library Mathlib. The Lean proofs were written by Claude Code. They use no unproved assumptions beyond the standard axioms of Lean, and they differ from the proofs in this paper at a few steps. The code is available at \url{https://github.com/alorent-mathcodes/marstrand-density-norms}. The author takes full responsibility for the content of the paper.

\subsection{Notation}\label{sec:notation}
Radon measures are non-negative and finite on bounded sets. $\spt\nu$ is the support of $\nu$, $\nu\llcorner A$ is the restriction of $\nu$ to $A$, $\Leb^n$ is Lebesgue measure and $\Haus^\alpha$ is Hausdorff measure; $m$-dimensional area is $\Haus^m$. $1_A$ is the characteristic function of a set $A$. $|z|$ is the Euclidean norm, $\mathbb S^{n-1}$ the Euclidean unit sphere of $\R^n$, $\ip zy$ the Euclidean inner product, $U(z,r)$ the open Euclidean ball, and $e^\perp=\{z:\ip ze=0\}$. The \emph{gauge} of a convex body $\Kc$ with $0$ in its interior is
\begin{equation}\label{eq:gauge}
N(z)=\inf\{s>0:z\in s\Kc\}\qquad(z\in\R^n).
\end{equation}
We have $N(z+w)\le N(z)+N(w)$ and $N(sz)=sN(z)$ for $z,w\in\R^n$ and $s\ge0$. The equality $N(-z)=N(z)$ holds for all $z$ if and only if $-\Kc=\Kc$, and then $N$ is the norm with the closed unit ball $\Kc$. In every case
\[
B(z,r)=\{y\in\R^n:N(y-z)<r\},\qquad\overline{B(z,r)}=\{y\in\R^n:N(y-z)\le r\},
\]
and there is $\Lambda\ge1$, depending only on $\Kc$, with
\begin{equation}\label{eq:Lambda}
\Lambda^{-1}|z|\le N(z)\le\Lambda|z|\qquad(z\in\R^n).
\end{equation}
The letter $C$ denotes constants that may change from line to line and that depend only on $\Kc$, $\alpha$ and the constant $c$ of Definition~\ref{def:uniform}, and in Section~\ref{sec:marstrand} also on the function $\varphi$ fixed there, unless something else is said. $\mu_i\rightharpoonup\mu$ means $\int f\,d\mu_i\to\int f\,d\mu$ for every $f\in C_c(\R^n)$. A measure $\nu$ is \emph{carried by} a closed set $A$ if $\nu(\R^n\setminus A)=0$.

\section{Uniform measures and tangent measures}\label{sec:uniform}

This section collects known facts. $\Kc\subset\R^n$ is a convex body with $0$ in its interior and with the gauge $N$. It need not be symmetric. We include short proofs where the facts are usually stated for Euclidean balls.

\begin{definition}\label{def:uniform}
Let $\alpha>0$ and $c>0$. A Radon measure $\nu\ne0$ on $\R^n$ is \emph{$(c,\alpha)$-uniform} (for $\Kc$) if $\nu(B(z,r))=c\,r^\alpha$ for every $z\in\spt\nu$ and every $r>0$. For a Radon measure $\nu$, $y\in\R^n$ and $r>0$ let
\[
\nu_{y,r}(A)=r^{-\alpha}\,\nu(y+rA)\qquad(A\subset\R^n\text{ Borel}).
\]
A \emph{tangent measure} of $\nu$ at $y$ is a non-zero weak limit $\lim_i\nu_{y,r_i}$ with $r_i\downarrow0$. We write $\Tan(\nu,y)$ for the set of all tangent measures of $\nu$ at $y$. The number $\alpha$ is fixed in each statement, and we do not show in the notation that $\nu_{y,r}$ and $\Tan(\nu,y)$ depend on it.
\end{definition}

The following lemma is standard. For Euclidean balls the estimate in (a) is contained in \cite[Theorem~6.9(1)]{Mat}, and (c) with $\Kc_i=\Kc$ and $\alpha_i=\alpha$ is proved like \cite[Lemma~14.7(1)]{Mat}, with the compactness and semicontinuity theorems \cite[Theorems~1.23 and~1.24]{Mat}. We include the proof, because $\Kc$ need not be a Euclidean ball, and because (c) is needed for varying bodies $\Kc_i$ and exponents $\alpha_i$ in Section~\ref{sec:generic}.

\begin{lemma}\label{lem:basic}
Let $\alpha>0$, $c>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\nu$ is $(c,\alpha)$-uniform, then $\nu(\overline{B(z,r)})=cr^\alpha$ for $z\in\spt\nu$ and $r>0$, and $\nu(A)\le C\,\Haus^\alpha(A)$ for every Borel set $A$. In particular $\alpha\le n$, and $\nu(\{y\})=0$ for every $y$.
\item If $\nu$ is $(c,\alpha)$-uniform, $y\in\spt\nu$ and $r>0$, then $\nu_{y,r}$ is $(c,\alpha)$-uniform with $0$ in its support.
\item Let $\Kc_i$, $i\ge1$, be convex bodies with $0$ in their interiors that converge to $\Kc$ in the Hausdorff distance, and let $\alpha_i\to\alpha$. Let $\nu_i$ be $(c,\alpha_i)$-uniform for $\Kc_i$ with $0\in\spt\nu_i$. Then a subsequence of $\nu_i$ converges weakly. If $\nu_i\rightharpoonup\nu$, then $\nu$ is $(c,\alpha)$-uniform for $\Kc$, and $0\in\spt\nu$. Moreover, every point of $\spt\nu$ is a limit of points $y_i\in\spt\nu_i$, and if $y_i\in\spt\nu_i$ and $y_i\to y$, then $y\in\spt\nu$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The first claim holds because $\overline{B(z,r)}$ is the intersection of the sets $B(z,s)$, $s>r$. For $z\in\spt\nu$ and $r>0$ we have $\overline{U(z,r)}\subset\overline{B(z,\Lambda r)}$ by \eqref{eq:Lambda}, so $\nu(\overline{U(z,r)})\le c\Lambda^\alpha r^\alpha$. By \cite[Theorem~6.9(1)]{Mat}, applied to $A\cap\spt\nu$, this gives the second claim, because $\nu(\R^n\setminus\spt\nu)=0$. If $\alpha>n$, then $\Haus^\alpha=0$ on $\R^n$, so $\nu=0$, which is excluded. Since $\alpha>0$, $\Haus^\alpha(\{y\})=0$.

(b) We have $\spt\nu_{y,r}=r^{-1}(\spt\nu-y)$. If $z$ is in this set, then $y+rz\in\spt\nu$ and $\nu_{y,r}(B(z,s))=r^{-\alpha}\nu(B(y+rz,rs))=c\,s^\alpha$ for $s>0$.

(c) Let $N_i$ be the gauge of $\Kc_i$ and $B_i(z,r)=z+r\operatorname{int}\Kc_i$. Since $\Kc_i\to\Kc$ and $0$ is in the interior of $\Kc$, $N_i\to N$ uniformly on compact sets. So \eqref{eq:Lambda} holds for all $N_i$ with large $i$, with a constant $\Lambda$ that does not depend on $i$. Since $\nu_i(B_i(0,R))=cR^{\alpha_i}$ for every $R>0$, the measures $\nu_i$ are bounded on compact sets, uniformly in $i$, and a subsequence converges.

Let $\nu_i\rightharpoonup\nu$ and $y\in\spt\nu$. For each $\varrho>0$, $\liminf_i\nu_i(U(y,\varrho))\ge\nu(U(y,\varrho))>0$; so there are $y_i\in\spt\nu_i$ with $y_i\to y$. Now let $y_i\in\spt\nu_i$ be any sequence with a limit $y\in\R^n$, and let $0<s<r<t$. Since $N_i\to N$ locally uniformly and $y_i\to y$, for large $i$
\[
B_i(y_i,s)\subset\overline{B(y,r)}\qquad\text{and}\qquad B(y,r)\subset B_i(y_i,t).
\]
The first inclusion and upper semicontinuity on compact sets give $\nu(\overline{B(y,r)})\ge cs^\alpha$; the second and lower semicontinuity on open sets give $\nu(B(y,r))\le ct^\alpha$. Letting $s\uparrow r$ and $t\downarrow r$, we get $\nu(B(y,r))\le cr^\alpha\le\nu(\overline{B(y,r)})$ for every $r>0$. As $B(y,r)\supset\overline{B(y,r')}$ for $r'<r$, also $\nu(B(y,r))\ge cr^\alpha$. So $\nu(B(y,r))=cr^\alpha$ for every $r>0$. In particular $y\in\spt\nu$. With $y_i=0$ this gives $0\in\spt\nu$ and $\nu\ne0$. As every point of $\spt\nu$ is a limit of points $y_i\in\spt\nu_i$, $\nu$ is $(c,\alpha)$-uniform.
\end{proof}

By (b) and (c), with $\Kc_i=\Kc$ and $\alpha_i=\alpha$, a $(c,\alpha)$-uniform measure $\nu$ has tangent measures at every $y\in\spt\nu$. More precisely, every sequence $r_i\downarrow0$ has a subsequence along which $\nu_{y,r_i}$ converges, and the limit is $(c,\alpha)$-uniform with $0$ in its support.

The next lemma is also standard. For Euclidean balls (a) is \cite[Corollary~14.9]{Mat}, together with the compactness theorem \cite[Theorem~14.3]{Mat}. Part (b) does not depend on the choice of the balls, except for the normalisation of tangent measures. The closedness is noted in \cite[2.3(3)]{Pre}, and the statement on $\nu_{y,r}$ is due to Preiss \cite[Theorem~2.12]{Pre}; see also \cite[Theorem~14.16]{Mat}.

\begin{lemma}[tangent measures of measures with density]\label{lem:tangents}
Let $\mu\ne0$ be a Radon measure with positive finite $\alpha$-density for $\Kc$. Then $\alpha\ge0$. If $\alpha>0$, then for $\mu$-almost every $z$, with $c=\Theta^\alpha(\mu,z)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item every sequence $r_i\downarrow0$ has a subsequence along which $\mu_{z,r_i}$ converges weakly, and every limit is $(c,\alpha)$-uniform with $0$ in its support;
\item $\Tan(\mu,z)$ is closed under weak limits, and if $\nu\in\Tan(\mu,z)$, $y\in\spt\nu$ and $r>0$, then $\nu_{y,r}\in\Tan(\mu,z)$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $\alpha<0$, then $r^{-\alpha}\mu(B(z,r))\to0$ for every $z$, so $\alpha\ge0$. Let $\alpha>0$.

(a) This is Marstrand's argument; see \cite[Chapter~14]{Mat}. Let $f_r(y)=r^{-\alpha}\mu(B(y,r))$. By the theorems of Lusin and Egorov, $\mu$-almost all of $\R^n$ is covered by countably many compact sets $Q$ on which $\Theta^\alpha(\mu,\,\cdot\,)$ is continuous and $f_r\to\Theta^\alpha(\mu,\,\cdot\,)$ uniformly as $r\to0$. Egorov's theorem applies, although $r$ is a continuous parameter: $f_r(y)$ is a Borel function of $y$ and left-continuous in $r$, so the suprema over $r\in(0,\frac1j)$ can be taken over rational $r$. Let $z$ be a density point of such a set $Q$, that is, $\mu(U(z,r)\setminus Q)/\mu(U(z,r))\to0$. Since $\mu(U(z,r))\le C_zr^\alpha$ for small $r$, and $\mu$ is finite on bounded sets, the measures $\mu_{z,r}$ are bounded on compact sets, uniformly in $r<1$, and subsequences converge. Let $\mu_{z,r_i}\rightharpoonup\nu$. If $y\in\spt\nu$, then $\liminf_ir_i^{-\alpha}\mu(U(z+r_iy,r_i\varrho))>0$ for every $\varrho>0$, while $r_i^{-\alpha}\mu(U(z+r_iy,r_i\varrho)\setminus Q)\to0$; so there are $z_i\in Q$ with $(z_i-z)/r_i\to y$. By uniform convergence on $Q$ and the continuity of the density on $Q$, $r_i^{-\alpha}\mu(B(z_i,r_is))\to cs^\alpha$ for every $s>0$. As in the proof of Lemma~\ref{lem:basic}(c), $\nu(B(y,r))=cr^\alpha$ for every $r>0$. The same argument with $z_i=z$ gives $0\in\spt\nu$ and $\nu\ne0$.

(b) The closedness follows from (a) by a diagonal argument, since weak convergence is metrisable on sets of measures that are uniformly bounded on compact sets. For the second statement we use the tangent measures in the sense of \cite[Definition~14.1]{Mat}. These are the non-zero weak limits of measures $A\mapsto a_i\,\mu(z+r_iA)$ with $r_i\downarrow0$ and arbitrary numbers $a_i>0$. Let $z$ be a point as in (a). We claim that every tangent measure in this sense is a positive multiple of a member of $\Tan(\mu,z)$. To see this, note that by (a) the measures $\mu_{z,r_i}$ converge along a subsequence to a measure $\eta\in\Tan(\mu,z)$. Since $\eta\ne0$ and the measures $a_ir_i^\alpha\,\mu_{z,r_i}$ converge to a non-zero measure, the numbers $a_ir_i^\alpha$ converge along this subsequence to a number $t\in(0,\infty)$, and the limit is $t\eta$.

By \cite[Theorem~14.16(1)]{Mat}, $\mu$-almost every $z$ has the following property: if $\nu\in\Tan(\mu,z)$, $y\in\spt\nu$ and $r>0$, then $\nu_{y,r}$ is a tangent measure of $\mu$ at $z$ in the sense of \cite{Mat}. By the claim, $\nu_{y,r}=t\eta$ with $t>0$ and $\eta\in\Tan(\mu,z)$. By (a), $\eta$ is $(c,\alpha)$-uniform with $0\in\spt\eta$. By (a) and Lemma~\ref{lem:basic}(b), $\nu_{y,r}$ is $(c,\alpha)$-uniform with $0$ in its support. So $c=\nu_{y,r}(B(0,1))=t\,\eta(B(0,1))=tc$. Hence $t=1$ and $\nu_{y,r}=\eta\in\Tan(\mu,z)$.
\end{proof}

\subsection{Classes of uniform measures}\label{sec:class}
Both theorems follow from statements on classes of uniform measures. We fix a convex body $\Kc$ with $0$ in its interior and numbers $\alpha>0$ and $c>0$. Let $\Tf$ be a non-empty set of measures such that every $\nu\in\Tf$ is $(c,\alpha)$-uniform for $\Kc$, with these same numbers $c$ and $\alpha$, and has $0$ in its support. We call $\Tf$ \emph{closed under blow-ups} if
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item\label{it:T1} $\Tf$ is closed under weak limits;
\item\label{it:T2} if $\nu\in\Tf$, $y\in\spt\nu$ and $r>0$, then $\nu_{y,r}\in\Tf$, where $\nu_{y,r}(A)=r^{-\alpha}\,\nu(y+rA)$ as in Definition~\ref{def:uniform}.
\end{enumerate}
By \ref{it:T1}, \ref{it:T2} and Lemma~\ref{lem:basic}(c), tangent measures of members of $\Tf$ at points of their supports exist and belong to $\Tf$. We say that $\Tf$ is \emph{non-degenerate} if no member of $\Tf$ is carried by a linear subspace of dimension $n-1$.

\begin{lemma}\label{lem:reduction}
Let $\mu\ne0$ be a Radon measure on $\R^n$ with positive finite $\alpha$-density for $\Kc$, and let $\alpha>0$. For $\mu$-almost every $z$ there are $c>0$, a linear subspace $E\ne\{0\}$ of $\R^n$ and a non-empty set $\Tf_E\subset\Tan(\mu,z)$ of measures carried by $E$ with the following property. If $E$ is identified with $\R^k$, $k=\dim E$, by an orthonormal basis, then $\Tf_E$ is a set of $(c,\alpha)$-uniform measures for the convex body $\Kc\cap E$ that is closed under blow-ups and non-degenerate. Moreover $\alpha\le k$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:tangents}, for $\mu$-almost every $z$ the set $\Tf=\Tan(\mu,z)$ is a set of $(c,\alpha)$-uniform measures that is closed under blow-ups, with $c=\Theta^\alpha(\mu,z)$. We fix such a point $z$. Let $E$ be a linear subspace of the smallest dimension $k$ such that some member of $\Tf$ is carried by $E$. Then $k\ge1$, because uniform measures have no atoms. Let $\Tf_E$ be the set of all members of $\Tf$ that are carried by $E$. It satisfies \ref{it:T1}, because $E$ is closed, and \ref{it:T2}, because $\spt\nu\subset E$ for $\nu\in\Tf_E$. The gauge of $\Kc\cap E$ in $E$ is $N|_E$. So the members of $\Tf_E$ are $(c,\alpha)$-uniform for $\Kc\cap E$. By the choice of $k$ no member of $\Tf_E$ is carried by a subspace of dimension $k-1$. The last claim is Lemma~\ref{lem:basic}(a) in $E$.
\end{proof}

A flat measure on $E$ of dimension $m$ is a flat measure on $\R^n$ of dimension $m$. So it is enough to study non-degenerate classes.

\section{Proof of Theorem~\ref{thm:A}}\label{sec:marstrand}

\begin{proposition}\label{prop:core}
Let $\Kc\subset\R^n$ be the closed unit ball of a norm $N$, let $\alpha>0$ and $c>0$, and let $\Tf$ be a non-empty set of $(c,\alpha)$-uniform measures for $\Kc$ that is closed under blow-ups and non-degenerate. Then $\alpha=n$, and $\Tf$ contains a positive multiple of $\Leb^n$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:A}, given Proposition~\ref{prop:core}]
By Lemma~\ref{lem:tangents}, $\alpha\ge0$. Let $\alpha>0$. For $\mu$-almost every $z$ let $E$ and $\Tf_E$ be as in Lemma~\ref{lem:reduction}. The body $\Kc\cap E$ is the closed unit ball of the norm $N|_E$. By Proposition~\ref{prop:core} in $E$, $\alpha=\dim E\in\{1,\dots,n\}$, and $\Tf_E$ contains a positive multiple of $\alpha$-dimensional area on $E$. This is a flat measure of dimension $\alpha$, and it belongs to $\Tan(\mu,z)$.
\end{proof}

The rest of this section proves Proposition~\ref{prop:core}. \emph{In this section $\Kc$, $N$ and $\Tf$ satisfy its hypotheses.} So no member of $\Tf$ is carried by a hyperplane through $0$.

\subsection{Points where the norm is not differentiable}
Let $D$ be the set of all $y\in\R^n$ at which $N$ is not differentiable. This is a Borel set, $0\in D$, and $tD=D$ for $t>0$; also $-D=D$, since $N$ is even. If $N$ is of class $C^1$ off $0$, the following lemma is trivial.

\begin{lemma}\label{lem:sing}
If $\nu\in\Tf$ and $x\in\spt\nu$, then $\nu(x+D)=0$.
\end{lemma}
\begin{proof}
\strat{Near a point $y$ of $D$ at which the subdifferential of $N$ contains two vectors $a\ne b$, the other points with nearly the same property lie close to the hyperplane through $y$ orthogonal to $b-a$, because the subdifferential is monotone. So a measure that charges $D$ has a tangent measure carried by a hyperplane.}
By \ref{it:T2} we may assume $x=0$. Suppose that $\nu(D)>0$. For $y\in\R^n$ let \[\partial N(y)=\{a\in\R^n:\ \ip a{z-y}\le N(z)-N(y)\ \text{ for all }z\in\R^n\}\]be the subdifferential, a non-empty compact convex set, which has more than one element if and only if $y\in D$ \cite[Sections~23 and~25]{Roc}. For $m\in\mathbb N$ and $v,w\in\mathbb Q^n$ let
\[
A_m(v,w)=\bigl\{y\in\R^n:\ \partial N(y)\cap\overline{U(v,\tfrac1m)}\ne\emptyset\ \text{ and }\ \partial N(y)\cap\overline{U(w,\tfrac1m)}\ne\emptyset\bigr\}.
\]
These sets are closed. This is a standard property of subdifferentials \cite[Section~24]{Roc}. To see it, let $y_i\in A_m(v,w)$ with $y_i\to y$, and let $a_i\in\partial N(y_i)\cap\overline{U(v,\frac1m)}$. The vectors $a_i$ are in a fixed compact set, so along a subsequence $a_i\to a\in\overline{U(v,\frac1m)}$. For every $z\in\R^n$ we let $i\to\infty$ in $\ip{a_i}{z-y_i}\le N(z)-N(y_i)$ and get $\ip a{z-y}\le N(z)-N(y)$. So $a\in\partial N(y)\cap\overline{U(v,\frac1m)}$. The same argument applies to $w$ in place of $v$, and $y\in A_m(v,w)$. There are countably many sets $A_m(v,w)$. By the differentiation theorem for Radon measures \cite[Corollary~2.14]{Mat}, which holds for open balls as well as for closed balls, because an open ball is the union of an increasing sequence of closed balls with the same centre, there is a point $y\in D\cap\spt\nu$ that is a $\nu$-density point of each set $A_m(v,w)$ that contains it.

Let $a,b\in\partial N(y)$, $a\ne b$. For $m\in\mathbb N$ choose $v,w\in\mathbb Q^n$ with $|v-a|\le\frac1m$ and $|w-b|\le\frac1m$. Then $y\in A_m(v,w)$. Let $y'\in A_m(v,w)$. There are $a',b'\in\partial N(y')$ with $|a'-a|\le\frac2m$ and $|b'-b|\le\frac2m$. Since $b\in\partial N(y)$ and $a'\in\partial N(y')$, we have $\ip b{y'-y}\le N(y')-N(y)$ and $\ip{a'}{y-y'}\le N(y)-N(y')$. Hence $\ip b{y'-y}\le\ip{a'}{y'-y}$, and
\[
\ip{b-a}{y'-y}\le\ip{a'-a}{y'-y}\le\tfrac2m|y'-y|.
\]
In the same way, $a\in\partial N(y)$ and $b'\in\partial N(y')$ give $\ip a{y'-y}\le\ip{b'}{y'-y}$, and
\[
-\ip{b-a}{y'-y}\le\ip{b'-b}{y'-y}\le\tfrac2m|y'-y|.
\]
So $|\ip{b-a}{y'-y}|\le\frac2m|y'-y|$ for every $y'\in A_m(v,w)$.

Let $\zeta\in\Tf$ be a tangent measure of $\nu$ at $y$. Since $y$ is a density point of $A_m(v,w)$ and $\nu(U(y,r))\le Cr^\alpha$, $\zeta$ is carried by the closed set $\{w':|\ip{b-a}{w'}|\le\frac2m|w'|\}$. This holds for every $m$. So $\zeta$ is carried by the hyperplane $(b-a)^\perp$, a contradiction.
\end{proof}

\subsection{The identity of order one}
We fix a function $\varphi\in C^\infty_c([0,\infty))$ that is non-negative, non-increasing, constant near $0$ and not identically $0$. Let
\begin{equation}\label{eq:g}
g(y)=\nabla(\varphi\circ N)(y)=\varphi'(N(y))\,\nabla N(y)\quad(y\in\R^n\setminus D),\qquad g(y)=0\quad(y\in D).
\end{equation}
The function $\varphi\circ N$ is Lipschitz with compact support, so $g$ is a bounded Borel function with compact support. Since $N$ is even, $g$ is odd.

\begin{lemma}\label{lem:order1}
Let $\nu\in\Tf$, $x\in\spt\nu$ and $r>0$. Then $\int g\bigl(\frac{z-x}r\bigr)\,d\nu(z)=0$.
\end{lemma}
\begin{proof}
By \ref{it:T2} we may assume $x=0$ and $r=1$. Let $F(u)=\int\varphi(N(z-u))\,d\nu(z)$. By Lemma~\ref{lem:sing}, $\varphi\circ N$ is differentiable at $\nu$-almost every $z$: for $z\notin D$ this is clear, and $\nu(D)=0$. The difference quotients are bounded and vanish outside a fixed compact set. By dominated convergence $F$ is Fr\'echet differentiable at $0$, with $\nabla F(0)=-\int g\,d\nu$.

We show that $F$ is constant on $\spt\nu$. Since $\varphi$ is non-increasing and has compact support, $\varphi(s)=\int_0^\infty(-\varphi'(t))\,1_{\{s<t\}}\,dt$ for every $s\ge0$, and $-\varphi'\ge0$. By Fubini's theorem (compare \cite[Theorem~1.15]{Mat}), for every $u\in\R^n$,
\[
F(u)=\int_0^\infty(-\varphi'(t))\,\nu\bigl(\{z:N(z-u)<t\}\bigr)\,dt=\int_0^\infty(-\varphi'(t))\,\nu(B(u,t))\,dt.
\]
If $u\in\spt\nu$, then $\nu(B(u,t))=c\,t^\alpha$ for every $t>0$, and therefore $F(u)=c\int_0^\infty(-\varphi'(t))\,t^\alpha\,dt$. This number does not depend on $u$. So $F$ is constant on $\spt\nu$.

Hence $\ip{\nabla F(0)}u=o(|u|)$ for $u\in\spt\nu$, $u\to0$. So every tangent measure of $\nu$ at $0$ is carried by $\{w:\ip{\nabla F(0)}w=0\}$. As tangent measures of $\nu$ at $0$ are in $\Tf$, they are not carried by a hyperplane, and $\nabla F(0)=0$.
\end{proof}

\begin{remark}
The hypothesis that no member of $\Tf$ is carried by a hyperplane is essential here. If $\spt\nu$ is a smooth hypersurface near $x$, the argument only shows that $\int g(\frac{z-x}r)\,d\nu(z)$ is a normal vector at $x$, and in general it is not zero.
\end{remark}

\subsection{A divergence-free matrix field}
For $\nu\in\Tf$, $x\in\spt\nu$ and $r>0$ let $\tau_r(x)=\tau_r[\nu](x)$ be the $n\times n$ matrix with the entries
\begin{equation}\label{eq:tau}
\tau_r^{ij}(x)=\int g_i(y)\,y_j\,d\nu_{x,r}(y)\qquad(1\le i,j\le n).
\end{equation}
These are Borel functions of $x$, bounded by a constant that does not depend on $x$ and $r$. Let
\begin{equation}\label{eq:M}
M=\int\varphi(N(y))\,d\nu_{x,r}(y)=c\,\alpha\int_0^\infty\varphi(s)\,s^{\alpha-1}\,ds>0,
\end{equation}
which does not depend on $x\in\spt\nu$, $r>0$ and $\nu\in\Tf$.

\begin{lemma}\label{lem:trace}
$\tr\tau_r(x)=-\alpha M$ for every $\nu\in\Tf$, $x\in\spt\nu$ and $r>0$.
\end{lemma}
\begin{proof}
Let $y\notin D$. Differentiating the identity $N(ty)=tN(y)$, $t>0$, with respect to $t$ at $t=1$ gives $\ip{\nabla N(y)}y=N(y)$. So $\ip{g(y)}y=\varphi'(N(y))N(y)$ for $\nu_{x,r}$-almost every $y$, by Lemma~\ref{lem:sing}. By uniformity and integration by parts,
\[
\tr\tau_r(x)=\int\varphi'(N(y))\,N(y)\,d\nu_{x,r}(y)=c\,\alpha\int_0^\infty\varphi'(s)\,s^\alpha\,ds=-\alpha\,c\,\alpha\int_0^\infty\varphi(s)\,s^{\alpha-1}\,ds=-\alpha M.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:divfree}
Let $\nu\in\Tf$. There are $r_l\downarrow0$ and a bounded Borel matrix field $\tau=(\tau^{ij})$ on $\spt\nu$ such that $\tau_{r_l}\to\tau$ weakly\textup{*} in $L^\infty(\nu)$, and
\begin{equation}\label{eq:divfree}
\int\sum_{i,j=1}^n\partial_jX_i(x)\,\tau^{ij}(x)\,d\nu(x)=0\qquad\text{for every }X\in C^1_c(\R^n;\R^n).
\end{equation}
\end{lemma}
\begin{proof}
Since $L^1(\nu)$ is separable, a sequence $r_l$ and a limit $\tau$ exist. Let $X\in C_c^1(\R^n;\R^n)$ and $r\in(0,1)$. We multiply the identity of Lemma~\ref{lem:order1} by $X(x)$ and integrate:
\[
\iint\Bigl\langle g\Bigl(\frac{z-x}r\Bigr),X(x)\Bigr\rangle\,d\nu(z)\,d\nu(x)=0 .
\]
The integrand is bounded and vanishes outside a compact set. We exchange the names of the variables and use that $g$ is odd. So the same integral with $X(z)$ in place of $X(x)$ is also $0$, and
\[
\iint\Bigl\langle g\Bigl(\frac{z-x}r\Bigr),X(z)-X(x)\Bigr\rangle\,d\nu(z)\,d\nu(x)=0 .
\]
We expand $X(z)-X(x)$ to first order. The function $g$ is bounded and has compact support, by \eqref{eq:g}. So there is $R\ge1$ with $g(y)=0$ for $|y|>R$, and the integrand vanishes if $|z-x|>Rr$. For $x,z\in\R^n$ and $1\le i\le n$ let
\begin{equation}\label{eq:remainder}
q_i(x,z)=X_i(z)-X_i(x)-\sum_{j=1}^n\partial_jX_i(x)\,(z_j-x_j).
\end{equation}
Let $\delta(r)$ be the maximum over $i$ of $\sup\{|\nabla X_i(p)-\nabla X_i(p')|:\ p,p'\in\R^n,\ |p-p'|\le Rr\}$. By the mean value theorem, if $|z-x|\le Rr$,
\begin{equation}\label{eq:remainderbound}
|q_i(x,z)|\le\delta(r)\,Rr .
\end{equation}

We insert \eqref{eq:remainder} into the last double integral and get
\begin{equation}\label{eq:twoterms}
\begin{aligned}
0={}&\int\sum_{i,j=1}^n\partial_jX_i(x)\Bigl(\int g_i\Bigl(\frac{z-x}r\Bigr)(z_j-x_j)\,d\nu(z)\Bigr)d\nu(x)\\
&+\int\Bigl(\int\sum_{i=1}^ng_i\Bigl(\frac{z-x}r\Bigr)\,q_i(x,z)\,d\nu(z)\Bigr)d\nu(x).
\end{aligned}
\end{equation}

Let $x\in\spt\nu$ and $y=\frac{z-x}r$. Then $z_j-x_j=r\,y_j$, and by the definitions of $\nu_{x,r}$ and of $\tau_r^{ij}(x)$ in \eqref{eq:tau},
\[
\int g_i\Bigl(\frac{z-x}r\Bigr)(z_j-x_j)\,d\nu(z)
=r^\alpha\int g_i(y)\,r\,y_j\,d\nu_{x,r}(y)
=r^{\alpha+1}\,\tau_r^{ij}(x).
\]
One factor $r$ comes from $z_j-x_j$, and the factor $r^\alpha$ comes from the measure.

\emph{The remainder.} Let $x\in\spt\nu$. By \eqref{eq:Lambda}, $\overline{U(x,Rr)}\subset\overline{B(x,\Lambda Rr)}$, and by Lemma~\ref{lem:basic}(a) the $\nu$-measure of this set is at most $c(\Lambda Rr)^\alpha$. Since $g_i(\frac{z-x}r)=0$ for $|z-x|>Rr$, the bound \eqref{eq:remainderbound} gives
\begin{equation}\label{eq:remainderintegral}
\Bigl|\int\sum_{i=1}^ng_i\Bigl(\frac{z-x}r\Bigr)\,q_i(x,z)\,d\nu(z)\Bigr|
\le n\,\sup|g|\;\delta(r)\,Rr\;c(\Lambda Rr)^\alpha
= C_1\,\delta(r)\,r^{\alpha+1},
\end{equation}
where $C_1=n\,\sup|g|\,c\,\Lambda^\alpha R^{\alpha+1}$ does not depend on $x$ and $r$. Let $R'>0$ be such that $X=0$ outside $U(0,R')$. If $|x|>R'+R$ and $|z-x|\le Rr\le R$, then $X(x)=0$, $X(z)=0$ and $\partial_jX_i(x)=0$ for all $i$ and $j$, so $q_i(x,z)=0$ by \eqref{eq:remainder}. Hence the integral in \eqref{eq:remainderintegral} is $0$ for $|x|>R'+R$. So the second line of \eqref{eq:twoterms} has modulus at most $C_1\,\delta(r)\,r^{\alpha+1}\,\nu(\overline{U(0,R'+R)})$.

\emph{Division by $r^{\alpha+1}$.} We put the last two results into \eqref{eq:twoterms}, use $\nu(\R^n\setminus\spt\nu)=0$, and divide by $r^{\alpha+1}$:
\begin{equation}\label{eq:almostdivfree}
\Bigl|\int\sum_{i,j=1}^n\partial_jX_i(x)\,\tau_r^{ij}(x)\,d\nu(x)\Bigr|\le C_1\,\nu(\overline{U(0,R'+R)})\,\delta(r)\to0\qquad(r\to0).
\end{equation}

\emph{The limit.} The functions $\partial_jX_i$ are continuous with compact support, so they are in $L^1(\nu)$. Since $\tau_{r_l}^{ij}\to\tau^{ij}$ weakly\textup{*} in $L^\infty(\nu)$, for all $i$ and $j$
\[
\int\partial_jX_i(x)\,\tau_{r_l}^{ij}(x)\,d\nu(x)\to\int\partial_jX_i(x)\,\tau^{ij}(x)\,d\nu(x)\qquad(l\to\infty).
\]
We sum over $i$ and $j$. By \eqref{eq:almostdivfree} with $r=r_l$, the sum of the left-hand sides tends to $0$. So the sum of the right-hand sides is $0$, and this is \eqref{eq:divfree}.
\end{proof}

\begin{lemma}\label{lem:invariance}
Let $\nu$ and $\tau$ be as in Lemma~\ref{lem:divfree}. For $\nu$-almost every $x$, every tangent measure $\omega$ of $\nu$ at $x$ is invariant under all translations by vectors in the linear space spanned by the rows of $\tau(x)$.
\end{lemma}
\begin{proof}
Let $x\in\spt\nu$ be a Lebesgue point of $\tau$, that is, $\int_{U(x,r)}|\tau(z)-\tau(x)|\,d\nu(z)=o(r^\alpha)$ as $r\to0$. This holds for $\nu$-almost every $x$ \cite[Corollary~2.14]{Mat}. Let $\nu_{x,\varrho_l}\rightharpoonup\omega$, $\varrho_l\downarrow0$, and $f\in C_c^1(\R^n)$. Fix $i$. We use \eqref{eq:divfree} for the vector field whose $i$-th component is $z\mapsto f((z-x)/\varrho_l)$ and whose other components are $0$. We multiply \eqref{eq:divfree} by $\varrho_l^{1-\alpha}$ and then put $y=(z-x)/\varrho_l$, using the definition of $\nu_{x,\varrho_l}$:
\[
\begin{aligned}
0&=\varrho_l^{-\alpha}\int\sum_{j=1}^n\partial_jf\Bigl(\frac{z-x}{\varrho_l}\Bigr)\,\tau^{ij}(z)\,d\nu(z)\\
&=\int\sum_{j=1}^n\partial_jf(y)\,\tau^{ij}(x+\varrho_ly)\,d\nu_{x,\varrho_l}(y).
\end{aligned}
\]
We write $\tau^{ij}(x+\varrho_ly)=\tau^{ij}(x)+(\tau^{ij}(x+\varrho_ly)-\tau^{ij}(x))$ in the last integral and get
\begin{equation}\label{eq:limitsplit}
\int\sum_{j=1}^n\tau^{ij}(x)\,\partial_jf(y)\,d\nu_{x,\varrho_l}(y)
=-\int\sum_{j=1}^n\partial_jf(y)\,\bigl(\tau^{ij}(x+\varrho_ly)-\tau^{ij}(x)\bigr)\,d\nu_{x,\varrho_l}(y).
\end{equation}
We claim that the right-hand side of \eqref{eq:limitsplit} tends to $0$ as $l\to\infty$. To see this, let $R>0$ be such that $f=0$ outside $U(0,R)$. By the definition of $\nu_{x,\varrho_l}$, the modulus of the right-hand side is at most
\[
\sup|\nabla f|\int_{U(0,R)}|\tau(x+\varrho_ly)-\tau(x)|\,d\nu_{x,\varrho_l}(y)
=\sup|\nabla f|\;\varrho_l^{-\alpha}\int_{U(x,R\varrho_l)}|\tau(z)-\tau(x)|\,d\nu(z).
\]
Since $x$ is a Lebesgue point of $\tau$, the last integral is $o((R\varrho_l)^\alpha)=o(\varrho_l^\alpha)$. This proves the claim. The function $y\mapsto\sum_j\tau^{ij}(x)\,\partial_jf(y)$ is continuous with compact support, and $\nu_{x,\varrho_l}\rightharpoonup\omega$. So the left-hand side of \eqref{eq:limitsplit} tends to $\int\sum_j\tau^{ij}(x)\,\partial_jf(w)\,d\omega(w)$. Hence
\begin{equation}\label{eq:rowderivative}
\int\sum_{j=1}^n\tau^{ij}(x)\,\partial_jf(w)\,d\omega(w)=0\qquad\text{for every }f\in C_c^1(\R^n).
\end{equation}
For $s\in\R$ the function $w\mapsto f(w_1+s\tau^{i1}(x),\dots,w_n+s\tau^{in}(x))$ is also in $C_c^1(\R^n)$, so \eqref{eq:rowderivative} holds for it. We may differentiate under the integral, because the functions $\partial_jf$ are bounded with compact support and $\omega$ is finite on bounded sets. So
\[
\begin{aligned}
&\frac{d}{ds}\int f\bigl(w_1+s\tau^{i1}(x),\dots,w_n+s\tau^{in}(x)\bigr)\,d\omega(w)\\
&\qquad=\int\sum_{j=1}^n\tau^{ij}(x)\,\partial_jf\bigl(w_1+s\tau^{i1}(x),\dots,w_n+s\tau^{in}(x)\bigr)\,d\omega(w)=0 .
\end{aligned}
\]
Hence the first integral has the same value for every $s\in\R$ as for $s=0$, where it is $\int f(w)\,d\omega(w)$. This holds for every $f\in C_c^1(\R^n)$, and a Radon measure is determined by its integrals of these functions. So $\omega$ is invariant under the translations by multiples of the $i$-th row of $\tau(x)$. This is true for $i=1,\dots,n$, and by composing the translations we get the claim.
\end{proof}

\subsection{End of the proof of Proposition~\ref{prop:core}}
For $\nu\in\Tf$ let $I(\nu)$ be the set of all $w\in\R^n$ such that $\nu$ is invariant under the translation by $sw$ for every $s\in\R$. This is a linear subspace of $\R^n$. Choose $\zeta\in\Tf$ for which $\dim I(\zeta)$ is as large as possible. Let $W=I(\zeta)$ and $m=\dim W$.

\emph{Step 1: $m=\alpha$.} We apply Lemma~\ref{lem:divfree} to $\zeta$ and get a matrix field $\tau$. For every $x\in\spt\zeta$ and $r>0$ the measure $\zeta_{x,r}$ is invariant under translations in $W$; so $W\subset I(\omega)$ for every tangent measure $\omega$ of $\zeta$ at $x$. By Lemma~\ref{lem:invariance}, the rows of $\tau(x)$ are in $I(\omega)$ for $\zeta$-almost every $x$ and every such $\omega$. So
\begin{equation}\label{eq:rowsinI}
\begin{split}
&W\cup\bigl\{(\tau^{i1}(x),\dots,\tau^{in}(x)):i=1,\dots,n\bigr\}\subset I(\omega)\\
&\qquad\text{for all }\omega\in\Tan(\zeta,x)\text{ and $\zeta$-almost every }x .
\end{split}
\end{equation}
As $\omega\in\Tf$, the choice of $\zeta$ gives $\dim I(\omega)\le m=\dim W$. So $I(\omega)=W$, and by \eqref{eq:rowsinI} the rows of $\tau(x)$ are in $W$ for $\zeta$-almost every $x$.

The trace of a matrix can be computed in every orthonormal basis. Let $\mathsf e_1,\dots,\mathsf e_n$ be an orthonormal basis of $\R^n$ such that $\mathsf e_1,\dots,\mathsf e_m$ is a basis of $W$. Then
\begin{equation}\label{eq:tracebasis}
\tr\tau(x)=\sum_{j=1}^n\ip{\mathsf e_j}{\tau(x)\,\mathsf e_j}.
\end{equation}
Let $j>m$. Since the rows of $\tau$ are in $W$, we have $\tau(x)\,\mathsf e_j=0$ for $\zeta$-almost every $x$.

Let $j\le m$, $x\in\spt\zeta$ and $r>0$. By \eqref{eq:tau}, $\ip{\mathsf e_j}{\tau_r(x)\,\mathsf e_j}=\int\ip{g(y)}{\mathsf e_j}\,\ip y{\mathsf e_j}\,d\zeta_{x,r}(y)$. The function $f(y)=\varphi(N(y))\,\ip y{\mathsf e_j}$ is Lipschitz with compact support, and it is differentiable $\zeta_{x,r}$-almost everywhere, by Lemma~\ref{lem:sing}. By the invariance of $\zeta_{x,r}$ under translations in $W$, $\int s^{-1}\bigl(f(y+s\,\mathsf e_j)-f(y)\bigr)\,d\zeta_{x,r}(y)=0$ for $s\ne0$. For $s\to0$ dominated convergence shows that the integral of the derivative of $f$ in the direction $\mathsf e_j$ is $0$. By the product rule and \eqref{eq:g}, this derivative is $\ip{g(y)}{\mathsf e_j}\,\ip y{\mathsf e_j}+\varphi(N(y))$ for $\zeta_{x,r}$-almost every $y$. So, by \eqref{eq:M},
\[
\ip{\mathsf e_j}{\tau_r(x)\,\mathsf e_j}=-\int\varphi(N(y))\,d\zeta_{x,r}(y)=-M .
\]
This number does not depend on $x$ and $r$. So $\ip{\mathsf e_j}{\tau(x)\,\mathsf e_j}=-M$ for $\zeta$-almost every $x$.

By \eqref{eq:tracebasis}, $\tr\tau=-mM$ $\zeta$-almost everywhere. By Lemma~\ref{lem:trace}, $\tr\tau=-\alpha M$. Hence $m=\alpha$, and since $\alpha>0$ this excludes $m=0$. In particular $\alpha$ is an integer, and $1\le\alpha\le n$.

\emph{Step 2: $W=\R^n$.} We show that some tangent measure of $\zeta$ is carried by $W$. Since $0\in\spt\zeta$ and $\zeta$ is invariant under translations in $W$, we have $W\subset\spt\zeta$. As $\alpha=m$ by Step~1,
\begin{equation}\label{eq:ballsonW}
\zeta(B(w,r))=c\,r^m\qquad\text{for all }w\in W\text{ and }r>0 .
\end{equation}

First we show that $\zeta(W)>0$. By \eqref{eq:Lambda} and \eqref{eq:ballsonW}, $\zeta(U(w,r))\ge\zeta(B(w,r/\Lambda))=c\,\Lambda^{-m}r^m$ for all $w\in W$ and $r>0$. So the upper $m$-dimensional density of $\zeta$ is bounded from below by a positive constant on $W$. By \cite[Theorem~6.9(2)]{Mat}, $\zeta(W)>0$.

So there is a point $w\in W$ that is a $\zeta$-density point of $W$, by \cite[Corollary~2.14]{Mat}. That is, $\zeta(U(w,r)\setminus W)/\zeta(U(w,r))\to0$ for $r\to0$. By \eqref{eq:Lambda}, $B(w,r)\subset U(w,\Lambda r)\subset B(w,\Lambda^2r)$, and the last set has the measure $c\,\Lambda^{2m}r^m$ by \eqref{eq:ballsonW}. Hence
\begin{equation}\label{eq:outsideW}
r^{-m}\,\zeta(B(w,r)\setminus W)\to0\qquad(r\to0).
\end{equation}
Let $\omega$ be a tangent measure of $\zeta$ at $w$, that is, the weak limit of $\zeta_{w,r_i}$ for a sequence $r_i\downarrow0$. Let $R>0$. The set $B(0,R)\setminus W$ is open. Since $w\in W$, the map $y\mapsto w+r_iy$ maps it onto $B(w,Rr_i)\setminus W$. So, by \eqref{eq:outsideW},
\[
\omega(B(0,R)\setminus W)\le\liminf_{i\to\infty}\,\zeta_{w,r_i}(B(0,R)\setminus W)=\liminf_{i\to\infty}\,r_i^{-m}\,\zeta(B(w,Rr_i)\setminus W)=0 .
\]
This holds for every $R>0$, so $\omega$ is carried by $W$. But $\omega$ is in $\Tf$, and by hypothesis no member of $\Tf$ is carried by a linear subspace of dimension $n-1$. So $W=\R^n$. Hence $\alpha=m=n$, and $\zeta$ is invariant under all translations. By the uniqueness of Lebesgue measure, $\zeta$ is a positive multiple of $\Leb^n$.\qed

\begin{remark}\label{rem:odd}
The symmetry $-\Kc=\Kc$ is used in one place only, in the proof of Lemma~\ref{lem:divfree}, where $g$ has to be odd.
\end{remark}

\section{Convex bodies with analytic boundary}\label{sec:analytic}

In this section we prove Theorem~\ref{thm:D}. Let $\Kc\subset\R^n$ be a convex body with $0$ in its interior and with the gauge $N$. We say that $\Kc$ is \emph{analytic} if its boundary is a real-analytic hypersurface. For $n=1$ every $\Kc$ is analytic. If $\Kc$ is analytic, then $N$ is real-analytic on $\R^n\setminus\{0\}$, by the implicit function theorem: the tangent hyperplane of $\partial\Kc$ at a point is a supporting hyperplane of $\Kc$, so it does not contain $0$, and the rays from $0$ are not tangent to $\partial\Kc$.

\begin{lemma}\label{lem:section}
Let $\Kc\subset\R^n$ be analytic.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $E\ne\{0\}$ is a linear subspace of $\R^n$, then $\Kc\cap E$ is analytic as a convex body in $E$.
\item The boundary of $\Kc$ contains no line segment of positive length.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The gauge of $\Kc\cap E$ is $N|_E$, which is real-analytic on $E\setminus\{0\}$, and its gradient is not $0$ there, because the derivative of $N$ at $v$ in the direction $v$ is $N(v)>0$. So the relative boundary $\{v\in E:N(v)=1\}$ of $\Kc\cap E$ in $E$ is a real-analytic hypersurface of $E$.

(b) Suppose that the segment between two points $p\ne p'$ is contained in $\partial\Kc$. The line through $p$ and $p'$ lies in a supporting hyperplane of $\Kc$ at the midpoint of the segment. So it does not contain $0$, and the function $t\mapsto N(p+t(p'-p))$ is real-analytic on $\R$. It is equal to $1$ for $0\le t\le1$, so it is equal to $1$ for all $t\in\R$. This is false, since $N(z)\to\infty$ for $|z|\to\infty$.
\end{proof}

\subsection{Identities of all orders}
\begin{lemma}\label{lem:allorders}
Let $N$ be of class $C^\infty$ on $\R^n\setminus\{0\}$, let $\Tf$ be a non-empty set of $(c,\alpha)$-uniform measures for $\Kc$ that is closed under blow-ups and non-degenerate, and let $\varphi\in C^\infty((0,\infty))$ be constant near $0$ and equal to $0$ for large arguments. Then for every $\nu\in\Tf$ and every multi-index $\beta\ne0$
\begin{equation}\label{eq:allorders}
\int\partial^\beta(\varphi\circ N)\,d\nu=0 .
\end{equation}
\end{lemma}
\begin{proof}
\strat{A function of class $C^1$ that is constant on the support has gradient zero there, since otherwise a tangent measure would be carried by a hyperplane. We use this for a kernel average, and then again for its derivatives. No symmetry of $\Kc$ is needed.}
\emph{Claim. If a real-valued function $f\in C^1(\R^n)$ is constant on $\spt\nu$, then $\nabla f(x)=0$ for every $x\in\spt\nu$.} For $y\in\spt\nu$, $y\to x$, we have $\ip{\nabla f(x)}{y-x}=o(|y-x|)$. So every tangent measure of $\nu$ at $x$ is carried by $\{w:\ip{\nabla f(x)}w=0\}$. Tangent measures of $\nu$ at $x$ exist and belong to $\Tf$, so they are not carried by a subspace of dimension $n-1$. This proves the claim.

The function $\varphi\circ N$, extended to $0$ by continuity, is constant near $0$. So it is of class $C^\infty$, and it has compact support. Hence $f_0(u)=\int\varphi(N(z-u))\,d\nu(z)$ is of class $C^\infty$ on $\R^n$. For $u\in\spt\nu$ the image of $\nu$ under $z\mapsto N(z-u)$ is the measure $c\,\alpha\,s^{\alpha-1}ds$ on $(0,\infty)$. So $f_0$ is constant on $\spt\nu$. By the claim the functions $\partial_if_0$, $1\le i\le n$, vanish on $\spt\nu$. If a derivative $\partial^\beta f_0$ vanishes on $\spt\nu$, then by the claim all functions $\partial_i\partial^\beta f_0$ vanish on $\spt\nu$. By induction all derivatives of $f_0$ of positive order vanish on $\spt\nu$. At the point $0\in\spt\nu$ this is \eqref{eq:allorders}.
\end{proof}

\subsection{A homogeneous average}
\begin{proposition}\label{prop:homog}
Let $\Kc\subset\R^n$ be analytic, let $\alpha\in(0,n)$ and $c>0$, and let $\Tf$ be a non-empty set of $(c,\alpha)$-uniform measures for $\Kc$ that is closed under blow-ups and non-degenerate. Then there is a Radon measure $\Xi$ on $\R^n$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Xi(rA)=r^\alpha\,\Xi(A)$ for all $r>0$ and all Borel sets $A\subset\R^n$.
\item $\Xi(-A)=\Xi(A)$ for all Borel sets $A\subset\R^n$.
\item For all $u\in\R^n$ and $r>0$ with $0\in B(u,r)$
\begin{equation}\label{eq:allballs}
\Xi(B(u,r))=c\,r^\alpha .
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
\strat{The average of a uniform measure over the points of its support is symmetric, because the two points of a pair can be exchanged. The average over all scales is homogeneous. The measure of $B(u,1)$ is then an analytic function of $u$ as long as $0\in B(u,1)$. All its derivatives at $u=0$ vanish, so it is constant.}
\emph{Step 1: Average over points.} Let $\nu\in\Tf$ and $B_1=B(0,1)$, so that $\nu(B_1)=c$. For $r>0$ let
\[
\Xi^{(r)}=\frac1c\int_{B_1}\nu_{x,r}\,d\nu(x).
\]
For $f\in C_c(\R^n)$ the number $\int f\,d\nu_{x,r}$ is continuous in $x$, so the average is well defined. For $\nu$-almost every $x$ we have $x\in\spt\nu$ and hence $\nu_{x,r}\in\Tf$. So $\Xi^{(r)}(B(0,s))=c\,s^\alpha$ for all $s>0$. 

We show that $\Xi^{(r)}$ is almost symmetric. Let $\psi:\R^n\to\R$ be continuous with compact support, and let $\tilde\psi(y)=\psi(-y)$. By the definition of $\Xi^{(r)}$,
\begin{equation}\label{eq:pairs}
c\,r^\alpha\int\psi\,d\Xi^{(r)}=\int_{B_1}\int_{B_1}\psi\Bigl(\frac{z-x}r\Bigr)\,d\nu(z)\,d\nu(x)+D_\psi(r),
\end{equation}
where $D_\psi(r)$ is the integral of the same function over the pairs $(x,z)$ with $x\in B_1$ and $z\notin B_1$. In the rest of this step $C$ may also depend on $\psi$. Since $\psi$ is continuous with compact support, it is bounded, and there is $C$ with $N(w)\le C$ for all $w\in\spt\psi$. If the integrand $\psi\bigl(\frac{z-x}r\bigr)$ is not $0$, then $\frac{z-x}r\in\spt\psi$, so $N(z-x)=r\,N\bigl(\frac{z-x}r\bigr)\le Cr$. For such pairs with $x\in B_1$ and $z\notin B_1$ we have $N(x)\ge N(z)-N(z-x)\ge1-Cr$. For $x\in\spt\nu$ these $z$ lie in the closed ball $\overline{B(x,Cr)}$, and $\nu(\overline{B(x,Cr)})=c(Cr)^\alpha$. So for small $r$
\[
|D_\psi(r)|\le C\,r^\alpha\,\nu\bigl(B(0,1)\setminus B(0,1-Cr)\bigr)=C\,r^\alpha\,c\,\bigl(1-(1-Cr)^\alpha\bigr)\le C\,r^{\alpha+1}.
\]
Here we used that $\nu(B(0,s))=c\,s^\alpha$ for all $s>0$, and that $1-(1-t)^\alpha\le\max\{1,\alpha\}\,t$ for $0\le t\le1$.

The double integral in \eqref{eq:pairs} does not change if $\psi$ is replaced by $\tilde\psi$. To see this, we exchange the names of $x$ and $z$ and then, by Fubini's theorem, the order of integration. This holds although $\nu$ need not be symmetric: the exchange replaces $z-x$ by $-(z-x)$. So
\begin{equation}\label{eq:almostsym}
\Bigl|\int\psi\,d\Xi^{(r)}-\int\tilde\psi\,d\Xi^{(r)}\Bigr|\le C\,r\qquad(0<r\le1).
\end{equation}
For small $r$ this follows from the estimate of $D_\psi(r)$ and $D_{\tilde\psi}(r)$. For the other $r$ it holds with a larger constant, because the integrals are bounded by a constant that does not depend on $r$.

\emph{Step 2: Average over scales.} For $0<\varepsilon<1$ let
\begin{equation}\label{eq:Xieps}
\Xi_\varepsilon=\frac1{\log\frac1\varepsilon}\int_\varepsilon^1\Xi^{(r)}\,\frac{dr}r .
\end{equation}
For $f\in C_c(\R^n)$ the number $\int f\,d\Xi^{(r)}$ is continuous in $r$, so this average is well defined. We have $\Xi_\varepsilon(B(0,s))=c\,s^\alpha$ for all $s>0$. Therefore there are $\varepsilon_i\downarrow0$ such that $\Xi_{\varepsilon_i}$ converges weakly to a measure $\Xi$. By semicontinuity on open and on compact sets, $\Xi(B(0,s))\le c\,s^\alpha\le\Xi(\overline{B(0,s)})$ for all $s>0$, and so $\Xi(B(0,s))=c\,s^\alpha$ for all $s>0$.

We show (a). Let $s>0$ and $f\in C_c(\R^n)$. We choose $t>0$ such that $f=0$ outside $B(0,t)$. Since $\Xi^{(r)}(B(0,t))=c\,t^\alpha$ for all $r>0$, we have
\[
\Bigl|\int f\,d\Xi^{(r)}\Bigr|\le\max|f|\;\Xi^{(r)}(B(0,t))=c\,t^\alpha\max|f|\qquad\text{for all }r>0 .
\]
We denote the number $c\,t^\alpha\max|f|$ by $C$. It depends on $f$, but not on $r$. Hence for $0<r_1<r_2$
\begin{equation}\label{eq:logbound}
\Bigl|\int_{r_1}^{r_2}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r\Bigr|\le\int_{r_1}^{r_2}C\,\frac{dr}r=C\log\frac{r_2}{r_1}.
\end{equation}
So the bound depends only on the quotient of the endpoints $r_1$ and $r_2$.

Since $(\nu_{x,r})_{0,s}=\nu_{x,rs}$, we have $(\Xi^{(r)})_{0,s}=\Xi^{(rs)}$. Moreover, $\frac{dr}r$ does not change if $r$ is replaced by $rs$. So $(\Xi_\varepsilon)_{0,s}$ is the same average as in \eqref{eq:Xieps}, but over $(\varepsilon s,s)$ in place of $(\varepsilon,1)$. We split the integral over $(\varepsilon s,s)$ at $\varepsilon$ and the integral over $(\varepsilon,1)$ at $s$, with the usual sign convention if a lower limit is larger than the upper limit. Then the integral from $\varepsilon$ to $s$ occurs twice, with opposite signs, and cancels:
\begin{align*}
&\log\frac1\varepsilon\,\Bigl(\int f\,d(\Xi_\varepsilon)_{0,s}-\int f\,d\Xi_\varepsilon\Bigr)=\int_{\varepsilon s}^{s}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r-\int_{\varepsilon}^{1}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r\\
&\qquad=\int_{\varepsilon s}^{\varepsilon}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r+\cancel{\int_{\varepsilon}^{s}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r}\\
&\qquad\qquad-\cancel{\int_{\varepsilon}^{s}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r}-\int_{s}^{1}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r\\
&\qquad=\int_{\varepsilon s}^{\varepsilon}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r-\int_{s}^{1}\Bigl(\int f\,d\Xi^{(r)}\Bigr)\frac{dr}r.
\end{align*}
In both integrals in the last line the quotient of the endpoints is $s$ or $\frac1s$, and does not contain $\varepsilon$. So by \eqref{eq:logbound} each of them is at most $C\,|\log s|$ in absolute value, and
\[
\Bigl|\int f\,d(\Xi_\varepsilon)_{0,s}-\int f\,d\Xi_\varepsilon\Bigr|\le\frac{2\,C\,|\log s|}{\log\frac1\varepsilon}\to0\qquad(\varepsilon\to0).
\]
With $\varepsilon=\varepsilon_i$ we get $\int f\,d\Xi_{0,s}=\int f\,d\Xi$ for all $f\in C_c(\R^n)$. So $\Xi_{0,s}=\Xi$, which is (a).

We show (b). Let $C$ be the constant in \eqref{eq:almostsym}, which may depend on $\psi$. By \eqref{eq:almostsym}, the integrals of $\psi$ and $\tilde\psi$ with respect to $\Xi_\varepsilon$ differ by at most
\[
\frac1{\log\frac1\varepsilon}\int_\varepsilon^1C\,r\,\frac{dr}r\le\frac C{\log\frac1\varepsilon}\to0\qquad(\varepsilon\to0).
\]
So $\int\psi\,d\Xi=\int\tilde\psi\,d\Xi$ for all $\psi\in C_c(\R^n)$. This is (b).

\emph{Step 3: Derivatives at $0$.} Let $\varphi\in C^\infty((0,\infty))$ be non-increasing, constant near $0$ and equal to $0$ for large arguments, with $\varphi'=0$ outside $[1,2]$ and $\varphi'\not\equiv0$. Let $\beta\ne0$ be a multi-index. The function $\partial^\beta(\varphi\circ N)$ is continuous with compact support. By Lemma~\ref{lem:allorders} its integral with respect to every member of $\Tf$ is $0$. By \ref{it:T2} this holds for $\nu_{x,r}$ with $x\in\spt\nu$, so it holds for $\Xi^{(r)}$ for every $r>0$, for the averages $\Xi_\varepsilon$ and for their limit $\Xi$. In other words, all derivatives of positive order of the function
\[
V_\varphi(u)=\int\varphi(N(z-u))\,d\Xi(z)
\]
vanish at $u=0$.

\emph{Step 4: Analyticity.} Let $u\in-\operatorname{int}\Kc$. Since $B(u,1)=u+\operatorname{int}\Kc$, this means that $0\in B(u,1)$. We define
\begin{equation}\label{eq:defVball}
V(u)=\Xi(B(u,1))\qquad(u\in-\operatorname{int}\Kc).
\end{equation}
By (a), property (c) says that $V(u)=c$ for all $u\in-\operatorname{int}\Kc$, and this is what we show. The set $-\operatorname{int}\Kc$ is open and connected. Let $\mathbb S^{n-1}=\{\theta\in\R^n:|\theta|=1\}$ be the Euclidean unit sphere. For $\theta\in\mathbb S^{n-1}$ and $u\in-\operatorname{int}\Kc$ the ray $\{s\theta:s\ge0\}$ starts at the point $0$ of $B(u,1)$. Since $B(u,1)$ is convex, open and bounded, there is exactly one number $\varrho(\theta,u)>0$ such that $s\theta\in B(u,1)$ for $0\le s<\varrho(\theta,u)$ and $s\theta\notin B(u,1)$ for $s\ge\varrho(\theta,u)$. At this number $N(\varrho(\theta,u)\theta-u)=1$. Since $N(\varrho(\theta,u)\theta-u)=1$ and $N(0)=0$, we have $\varrho(\theta,u)\theta-u\ne0$, so $N$ is real-analytic near this point. The function $s\mapsto N(s\theta-u)$ is convex, is less than $1$ at $s=0$ and equal to $1$ at $s=\varrho(\theta,u)$. So its derivative at $s=\varrho(\theta,u)$ is at least $(1-N(-u))/\varrho(\theta,u)>0$, and $s=\varrho(\theta,u)$ is the only positive solution of $N(s\theta-u)=1$. By the analytic implicit function theorem, applied to this equation for $s$, $\varrho$ is real-analytic in $(\theta,u)$. For Borel sets $\mathcal D\subset\mathbb S^{n-1}$ let $P(\mathcal D)=\alpha\,\Xi(\{s\theta:0<s<1,\ \theta\in\mathcal D\})$, where the factor $\alpha$ is the exponent in (a) and is chosen because $\int_0^1s^{\alpha-1}\,ds=\frac1\alpha$. $P$ is a finite measure on $\mathbb S^{n-1}$. By (a), for all $r>0$,
\begin{equation}\label{eq:cones}
\Xi(\{s\theta:0<s<r,\ \theta\in\mathcal D\})=\frac{r^\alpha}\alpha\,P(\mathcal D)=P(\mathcal D)\int_0^rs^{\alpha-1}\,ds ,
\end{equation}
and $\Xi(\{0\})=0$. By \eqref{eq:cones}, $\Xi$ is in polar coordinates the product of $s^{\alpha-1}ds$ on $(0,\infty)$ and $P$. Since $s\theta\in B(u,1)$ exactly for $0\le s<\varrho(\theta,u)$, we get from \eqref{eq:defVball} and \eqref{eq:cones}
\[
V(u)=\int_{\mathbb S^{n-1}}\int_0^{\varrho(\theta,u)}s^{\alpha-1}\,ds\,dP(\theta)=\frac1\alpha\int_{\mathbb S^{n-1}}\varrho(\theta,u)^\alpha\,dP(\theta).
\]%
We show that $V$ is real-analytic. A $C^\infty$ function $f$ is real-analytic if and only if every point has a neighbourhood on which $|\partial^\beta f|\le C\,\beta!\,R^{-|\beta|}$ for all multi-indices $\beta$, with constants $C,R>0$ that do not depend on $\beta$ \cite[Section~2.2]{KrP}. Let $u_0\in-\operatorname{int}\Kc$. The function $\varrho(\theta,u)$ is defined and real-analytic also for all $\theta\in\R^n\setminus\{0\}$. Since it is positive, $\varrho(\theta,u)^\alpha$ is real-analytic in $(\theta,u)$. By the criterion at the point $(\theta_0,u_0)$, every $\theta_0\in\mathbb S^{n-1}$ has a neighbourhood such that
\[
|\partial_u^\beta\,\varrho(\theta,u)^\alpha|\le C\,\beta!\,R^{-|\beta|}
\]
for all $\theta$ in this neighbourhood, all $u$ near $u_0$ and all $\beta$, with constants $C,R>0$ that may depend on $\theta_0$. Since $\mathbb S^{n-1}$ is compact, finitely many of these neighbourhoods cover it. With the largest $C$ and the smallest $R$, the estimate holds for all $\theta\in\mathbb S^{n-1}$, all $u$ near $u_0$ and all $\beta$. We differentiate under the integral and get $|\partial^\beta V(u)|\le\frac1\alpha\,C\,P(\mathbb S^{n-1})\,\beta!\,R^{-|\beta|}$ for all $u$ near $u_0$ and all $\beta$. So $V$ is real-analytic on $-\operatorname{int}\Kc$.

Since $V$ is real-analytic, it is equal to its Taylor series near $0$. We collect the terms of degree $j$ and write
\[
V(u)=\sum_{j\ge0}V_j(u)\quad\text{for }u\text{ near }0,\qquad\text{where}\quad V_j(u)=\sum_{|\beta|=j}\frac{\partial^\beta V(0)}{\beta!}\,u^\beta
\]
is a homogeneous polynomial of degree $j$. By (a), $\Xi(B(u,r))=r^\alpha\,V(u/r)$ if $0\in B(u,r)$. For all $s\ge0$ we have $\varphi(s)=\int_1^2|\varphi'(r)|\,1_{\{s<r\}}\,dr$, where $\varphi(0)$ is defined by continuity. With $s=N(z-u)$ and Fubini's theorem we get for small $u$
\[
V_\varphi(u)=\int_1^2|\varphi'(r)|\,\Xi(B(u,r))\,dr=\int_1^2|\varphi'(r)|\,r^\alpha\,V\Bigl(\frac ur\Bigr)\,dr=\sum_{j\ge0}V_j(u)\int_1^2|\varphi'(r)|\,r^{\alpha-j}\,dr .
\]
By Step~3 all terms with $j\ge1$ vanish. The integrals on the right-hand side are positive, so $V_j=0$ for $j\ge1$. Hence $V$ is constant near $0$, and by analyticity it is constant on $-\operatorname{int}\Kc$. Its value at $0$ is $\Xi(B(0,1))=c$. By (a) this is (c).
\end{proof}

\subsection{The average does not exist}
\begin{proposition}\label{prop:layer}
Let $\Kc\subset\R^n$, $n\ge1$, be a convex body with $0$ in its interior whose boundary contains no line segment of positive length. Let $0<\alpha<n$ and $c>0$. Then there is no Radon measure on $\R^n$ with the properties \textup{(a)}, \textup{(b)} and \textup{(c)} of Proposition~\ref{prop:homog}.
\end{proposition}
\begin{proof}
\strat{For $0<s<1$ consider the layer $S=\operatorname{int}\Kc\setminus s\operatorname{int}\Kc$. By (b) and (c) we can compute the average of $\Xi(S-x)$ over $x\in S$. For $s\to1$ it tends to $c\,(1-\frac\alpha n)>0$. But the layer shrinks to $\partial\Kc$, and $\Xi(\partial\Kc-x_0)=0$ for every $x_0\in\partial\Kc$.}
\emph{Step 1: The average over the layer.} Suppose that $\Xi$ is such a measure. For $A\subset\R^n$ and $x\in\R^n$ let $A-x=\{y-x:y\in A\}$, $-A=\{-y:y\in A\}$ and $|A|=\Leb^n(A)$. Property (c) with $u=-x$ says that
\begin{equation}\label{eq:constant}
\Xi(r\operatorname{int}\Kc-x)=c\,r^\alpha\qquad\text{for all }r>0\text{ and }x\in r\operatorname{int}\Kc .
\end{equation}
Let $0<s<1$ and $S=\operatorname{int}\Kc\setminus s\operatorname{int}\Kc$. All sets in this step are bounded, so their measures are finite. We use \eqref{eq:constant} with $r=1$ and with $r=s$ and get
\begin{equation}\label{eq:inside}
\Xi(S-x)=\Xi(\operatorname{int}\Kc-x)-\Xi(s\operatorname{int}\Kc-x)=c\,(1-s^\alpha)\qquad\text{for all }x\in s\operatorname{int}\Kc .
\end{equation}
Let $x\in S$. Then $x\in\operatorname{int}\Kc$, so \eqref{eq:constant} with $r=1$ gives $\Xi(\operatorname{int}\Kc-x)=c$. But $x\notin s\operatorname{int}\Kc$, so \eqref{eq:constant} with $r=s$ does not apply, and we do not know $\Xi(s\operatorname{int}\Kc-x)$. Therefore we only get
\begin{equation}\label{eq:layer}
\Xi(S-x)=c-\Xi(s\operatorname{int}\Kc-x)\qquad\text{for all }x\in S .
\end{equation}
We now compute the integral of the unknown term over $x\in S$. For bounded Borel sets $A,A'\subset\R^n$ we have
\begin{equation}\label{eq:exchange}
\begin{split}
\int_A\Xi(A'-x)\,dx&=\int\bigl|\{x\in A:x+z\in A'\}\bigr|\,d\Xi(z)=\int\bigl|\{y\in A':y-z\in A\}\bigr|\,d\Xi(z)\\
&=\int_{A'}\Xi\bigl(-(A-y)\bigr)\,dy=\int_{A'}\Xi(A-y)\,dy .
\end{split}
\end{equation}
The first equality is Fubini's theorem for the non-negative Borel function $(x,z)\mapsto1_A(x)\,1_{A'}(x+z)$. For the second, fix $z$. The translation $x\mapsto x+z$ maps $\{x\in A:x+z\in A'\}$ onto $\{y\in A':y-z\in A\}$ and does not change Lebesgue measure. The third is again Fubini's theorem, since $\{z:y-z\in A\}=-(A-y)$. The last one is (b).

By \eqref{eq:exchange} with $A=S$ and $A'=s\operatorname{int}\Kc$, and by \eqref{eq:inside},
\[
\int_S\Xi(s\operatorname{int}\Kc-x)\,dx=\int_{s\operatorname{int}\Kc}\Xi(S-y)\,dy=c\,(1-s^\alpha)\,s^n\,|\Kc| .
\]
Since $|S|=(1-s^n)\,|\Kc|$, this and \eqref{eq:layer} give
\begin{equation}\label{eq:mean}
\frac1{|S|}\int_S\Xi(S-x)\,dx=c\,\Bigl(1-s^n\,\frac{1-s^\alpha}{1-s^n}\Bigr).
\end{equation}

\emph{Step 2: The limit $s\to1$.} Since $\frac{1-s^\alpha}{1-s^n}\to\frac\alpha n$ for $s\to1$, the right-hand side of \eqref{eq:mean} tends to $c\,(1-\frac\alpha n)$. For every $s\in(0,1)$ there is a point $x_s\in S$ for which $\Xi(S-x_s)$ is at least the average \eqref{eq:mean}. We choose a sequence $s_j\to1$ such that $x_{s_j}$ converges to a point $x_0$. As $s_j\le N(x_{s_j})<1$, we have $N(x_0)=1$, that is, $x_0\in\partial\Kc$. Let $s_j\le N(y)<1$. Then $\frac y{N(y)}\in\partial\Kc$, and
\[
\Bigl|(y-x_{s_j})-\Bigl(\frac y{N(y)}-x_0\Bigr)\Bigr|\le\Bigl(\frac1{N(y)}-1\Bigr)|y|+|x_{s_j}-x_0|\le\Bigl(\frac1{s_j}-1\Bigr)\max_{w\in\Kc}|w|+|x_{s_j}-x_0| .
\]
The right-hand side does not depend on $y$ and tends to $0$ as $j\to\infty$. Now let $\delta>0$. For all large $j$ it is at most $\delta$, so the set $\{y-x_{s_j}:s_j\le N(y)<1\}$ is contained in the compact set $\{w\in\R^n:\operatorname{dist}(w,\partial\Kc-x_0)\le\delta\}$, where $\operatorname{dist}$ is the Euclidean distance. The measure $\Xi$ of this compact set is therefore at least the average \eqref{eq:mean} with $s=s_j$, for all large $j$, and hence at least $c\,(1-\frac\alpha n)$. For $\delta\to0$ these compact sets decrease to $\partial\Kc-x_0$, and we get
\begin{equation}\label{eq:positive}
\Xi(\partial\Kc-x_0)\ge c\,\Bigl(1-\frac\alpha n\Bigr)>0 .
\end{equation}

\emph{Step 3: The contradiction.} By (a), $\Xi(\{0\})=0$, and $\Xi$ is in polar coordinates the product of $t^{\alpha-1}dt$ on $(0,\infty)$ and a finite measure on $\mathbb S^{n-1}$. Let $\theta\in\mathbb S^{n-1}$. There is at most one $t>0$ with $x_0+t\theta\in\partial\Kc$. Otherwise $\partial\Kc$ contains $x_0$ and two points $x_0+t\theta$, $x_0+t'\theta$ with $0<t<t'$. A supporting hyperplane of $\Kc$ at the middle point $x_0+t\theta$ then contains the segment from $x_0$ to $x_0+t'\theta$, and this segment is in $\partial\Kc$. So the ray from $0$ in the direction $\theta$ meets $\partial\Kc-x_0$ in a set of measure $0$ for $t^{\alpha-1}dt$. Hence $\Xi(\partial\Kc-x_0)=0$. This contradicts \eqref{eq:positive}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}}
\begin{proof}[Proof of Theorem~\ref{thm:D}]
By Lemma~\ref{lem:tangents}, $\alpha\ge0$. Let $\alpha>0$. For $\mu$-almost every $z$ let $c$, $E$, $k=\dim E$ and $\Tf_E$ be as in Lemma~\ref{lem:reduction}. By Lemma~\ref{lem:section}(a) the body $\Kc\cap E$ is analytic, and by Lemma~\ref{lem:section}(b) in $E$ its boundary in $E$ contains no segments. By Lemma~\ref{lem:reduction} $\alpha\le k$. Suppose that $\alpha<k$. Then Propositions~\ref{prop:homog} and~\ref{prop:layer} in $E$ contradict each other. So $\alpha=k$. In particular $\alpha$ is an integer, and $\alpha\le n$.

It remains to find a flat measure in $\Tf_E$. We identify $E$ with $\R^k$. Let $\nu\in\Tf_E$. By Lemma~\ref{lem:basic}(a) with $\alpha=k$, $\nu=h\,\Leb^k$ with a bounded Borel function $h\ge0$. At $\nu$-almost every $x$ we have $x\in\spt\nu$, $h(x)>0$, and $x$ is a Lebesgue point of $h$. For such a point $x$, $\nu_{x,r}\rightharpoonup h(x)\,\Leb^k$ as $r\to0$. So $h(x)\,\Leb^k$ belongs to $\Tf_E\subset\Tan(\mu,z)$. It is flat, of dimension $k=\alpha$.
\end{proof}

The case $0<\alpha<1$ is included in this proof. That it is impossible is well known. The argument goes back to Marstrand \cite[Lemma~30]{Mar54}, who says that it was already well known at that time. For metric spaces see \cite[Section~3.2]{Lor3}, and also \cite[Remark~2.17]{DNM} and the references there.

\begin{remark}\label{rem:even}
The analyticity of the boundary is used in Step~4 of the proof of Proposition~\ref{prop:homog}, and to show that the boundary contains no segments. Proposition~\ref{prop:layer} needs only the latter. If the boundary of $\Kc$ is only of class $C^\infty$, then we still know that all derivatives of positive order of the function $V_\varphi$ vanish at $u=0$, but we do not know that $V$ is constant.

The hypothesis on segments in Proposition~\ref{prop:layer} cannot be omitted: if $\Kc=[-1,1]^n$ and $1\le m<n$, then the $m$-dimensional area on the subspace spanned by the first $m$ vectors of the standard basis has the properties (a), (b) and (c) with $\alpha=m$.
\end{remark}

\section{Generic convex bodies}\label{sec:generic}
\begin{proof}[Proof of Corollary~\ref{cor:generic}]
For $i\ge1$ let $J_i$ be the set of all $\alpha\in[0,n]$ whose distance from $\Z$ is at least $\frac1{i+2}$; it is compact. Let $O_i$ be the set of all $\Kc\in\mathcal K$ for which there is no $(1,\alpha)$-uniform measure with $0$ in its support, for any $\alpha\in J_i$. A $(1,\alpha)$-uniform measure has positive finite $\alpha$-density. So by Theorem~\ref{thm:D} the set $O_i$ contains all analytic bodies. These are dense in $\mathcal K$. To see this, note that the polytopes with $0$ in their interior are dense. Let $\{z:\ip{a_l}z\le1,\ l=1,\dots,p\}$ be such a polytope. For $t>\log p$ let $\Kc_t$ be the set of all $z$ with
\[
\sum_{l=1}^p\exp\bigl(t(\ip{a_l}z-1)\bigr)\le1 .
\]
The left-hand side is a convex real-analytic function of $z$, and at $z=0$ it is equal to $p\,e^{-t}<1$. So its gradient is not $0$ at the points where it is equal to $1$, because a convex function has its minimum at every critical point. Hence $\Kc_t$ is analytic. If $z\in\Kc_t$, then each term of the sum is at most $1$, so $\ip{a_l}z\le1$ for all $l$. Hence $\Kc_t$ is contained in the polytope. Now let $\delta\in(0,1)$, and let $z=(1-\delta)w$ with $w$ in the polytope. Then $\ip{a_l}z-1\le(1-\delta)-1=-\delta$ for all $l$, so the sum is at most $p\,e^{-t\delta}$, and this is at most $1$ if $t\ge\frac{\log p}\delta$. So for these $t$ the body $\Kc_t$ contains the polytope multiplied by $1-\delta$. Since $\delta$ is arbitrary, $\Kc_t$ converges to the polytope as $t\to\infty$. The set $O_i$ is open: let $\Kc_j\to\Kc$ in $\mathcal K$, and let $\nu_j$ be $(1,\alpha_j)$-uniform for $\Kc_j$ with $0\in\spt\nu_j$ and $\alpha_j\in J_i$. After passing to a subsequence, $\alpha_j\to\alpha\in J_i$, and $\alpha>0$. By Lemma~\ref{lem:basic}(c), after passing to a further subsequence, $\nu_j$ converges weakly to a measure that is $(1,\alpha)$-uniform for $\Kc$ with $0$ in its support. So the complement of $O_i$ is closed. The non-empty compact convex subsets of $\R^n$ form a complete metric space, and $\mathcal K$ is an open subset of it. So Baire's theorem holds in $\mathcal K$, and $\mathcal G=\bigcap_iO_i$ is a dense $G_\delta$ set in $\mathcal K$. If $\Kc\in\mathcal G$ and $\mu$ is as in the corollary, then $\alpha\ge0$, and if $\alpha>0$, Lemma~\ref{lem:tangents} gives a $(c,\alpha)$-uniform measure $\nu$ with $0\in\spt\nu$. Then $\alpha\le n$, and $c^{-1}\nu$ is $(1,\alpha)$-uniform. So $\alpha\notin J_i$ for every $i$, and $\alpha$ is an integer.
\end{proof}

\subsection*{Acknowledgement}
The author was supported in part by NSF grant DMS-2406283.

\end{document}